\documentclass[12pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{fullpage}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage[dvipsnames]{xcolor}
\usepackage[
  colorlinks=true,
  linkcolor=BrickRed,
  citecolor=Blue,
  urlcolor=Blue
]{hyperref}

\numberwithin{equation}{section}
\allowdisplaybreaks
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Pp}{\mathbb{P}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\PGL}{\operatorname{PGL}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\SPA}{\operatorname{SPA}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cC}{\mathcal C}

\title{Hypersurfaces with large automorphism groups at fixed degree and sufficiently many variables}

\author[J. Fu]{Jie Fu}
\address{Qiuzhen College, Tsinghua University, China}
\email{fu-j21@mails.tsinghua.edu.cn}
\date{}

\begin{document}

\begin{abstract}
For fixed $d\geq3$, we show that when $n$ is sufficiently large, the largest order of the automorphism group of a smooth degree-$d$ hypersurface in $\Pp^{n-1}_{\C}$ whose defining polynomial has no one-variable summand is
\[
 \begin{cases}
 (n+1)!, & d\text{ prime and }\gcd(n+1,d-1)=1,\\
 n!\beta^{n-1}, & \text{otherwise},
 \end{cases}
\]
where $\beta$ is the largest proper divisor of $d$. We also describe the defining forms with maximum group order and show that all are indecomposable.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}

Let $n,d\geq3$ and let $X_F\subseteq\Pp^{n-1}_{\C}$ be a smooth hypersurface defined by a homogeneous polynomial $F\in\C[x_1,\ldots,x_n]$ of degree $d$. Its group of linear automorphisms $\operatorname{Lin}(X_F)$ is finite. It equals $\Aut(X_F)$ when $(n,d)\notin\{(3,3),(4,4)\}$. For $n\geq4$, these are the theorems of Matsumura and Monsky \cite[Theorems~1 and~2]{MM63}. For plane curves, see \cite[Theorems~1.1 and~1.3]{Poonen}. Write
\[
 \Aut(F)=\{g\in\GL(n,\C):F\circ g=F\}.
\]
There is an exact sequence
\[
 1\longrightarrow\mu_d\longrightarrow\Aut(F)
 \longrightarrow\operatorname{Lin}(X_F)\longrightarrow1,
\]
where $\mu_d$ acts on $\C^n$ by scalars.

Yang, Yu, and Zhu \cite[Theorem~1.1]{YYZ} and Esser and Li \cite[Theorem~2.3]{EsserLi} independently proved that, for all but finitely many pairs $(n,d)$, the Fermat hypersurface $x_1^d+\cdots+x_n^d=0$ is the unique maximizer, up to isomorphism, of $|\operatorname{Lin}(X_F)|$ among smooth degree-$d$ hypersurfaces in $\Pp^{n-1}_{\C}$. Its group has order $d^{n-1}n!$. The cited theorems also describe the exceptional maximizers.

An \emph{additive decomposition} of $F$ is $F=F_1+\cdots+F_t$ in suitable linear coordinates, where $F_i$ are nonzero homogeneous polynomials in disjoint groups of variables. A decomposition is \emph{maximal} if no summand can be split further in this way. The maximal additive decomposition of $F$ is unique up to reordering and linear equivalence of its summands \cite[Theorem~3.7]{Kleppe}, \cite[Proposition~2.1(3)]{HuangLuYeZhang}. See Lemma~\ref{lem:maximal-splitting}.

The one-variable summands in the maximal decomposition are the \emph{Fermat summands}, which are of the form $x_i^d$ after rescaling. The form $F$ is \emph{indecomposable} if its maximal decomposition has one summand. Thus an indecomposable $F$ has no Fermat summands. Two forms $F$ and $F'$ in $n$ variables are \emph{linearly equivalent} if $F'=F\circ g$ for some $g\in\GL(n,\C)$.

We study the maximum of $|\operatorname{Lin}(X_F)|$ over smooth hypersurfaces whose defining forms have no Fermat summands.

Let $M_{n,d}$ be the maximum of $|\Aut(F)|$ over smooth degree-$d$ forms in $n$ variables without Fermat summands, and let $M_{n,d}^{\mathrm{ind}}$ be the corresponding maximum for indecomposable forms.

\begin{theorem}
\label{thm:sharp-intro}
Fix $d\geq3$. Let $q=q(d)$ be the smallest prime divisor of $d$ and write $\beta=d/q$. Then there exist $C_d>0$ and $N_d\geq3$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item For all $n\geq3$,
\[
 q\beta^n n!\leq M_{n,d}^{\mathrm{ind}}\leq M_{n,d}\leq C_d(n+1)!\beta^n.
\]
\item For all $n\geq N_d$,
\[
 M_{n,d}^{\mathrm{ind}}=M_{n,d}=
 \begin{cases}
 d(n+1)!,&d\text{ prime and }\gcd(n+1,d-1)=1,\\
 q\beta^n n!,&\text{otherwise}.
 \end{cases}
\]
\end{enumerate}
\end{theorem}

To prove the upper bounds, we use primitive block decompositions of $\Aut(F)$ as in \cite[Set-up~3.2]{YYZ} and \cite[Lemma~3.1]{EsserLi}, together with Collins's bounds for finite primitive linear groups \cite[Theorem~A]{CollinsPrimitive}. The order of the subgroup acting by scalars on the blocks is the index of the lattice generated by the block multidegrees of $F$. Hadamard's inequality gives an upper bound for this index.

When the permutation group on the one-dimensional blocks has small index, we use Pago's lemma \cite[Lemma~4.3.8]{Pago} to find alternating subgroups on disjoint collections of these blocks. These subgroups impose divisibility conditions on the multidegrees. Smoothness and the absence of Fermat summands force the resulting divisors to be proper divisors of $d$.

Propositions~\ref{prop:model-family} and~\ref{prop:symmetric-construction} give the lower bounds in Theorem~\ref{thm:sharp-intro}. Theorems~\ref{thm:composite-rigidity} and~\ref{thm:prime-rigidity} describe the forms with $|\Aut(F)|=M_{n,d}$ and determine their automorphism groups.

Dividing the maxima in Theorem~\ref{thm:sharp-intro} by $d$ gives the corresponding maxima of $|\operatorname{Lin}(X_F)|$. Theorem~\ref{thm:uniform-intro} gives a bound sharper than $d^n$ for abelian subgroups of $\Aut(F)$ when $F$ has no Fermat summands.

For $r\geq1$, let $\cO_{r,d}$ consist of the orders $|\Aut(F_0)|$ for smooth degree-$d$ forms $F_0$ in $r$ variables without Fermat summands. Each $\cO_{r,d}$ is finite by Theorem~\ref{thm:uniform-intro} and is nonempty for $r\geq3$ by Proposition~\ref{prop:model-family}. Write $\cO_{0,d}=\{1\}$. Order the pairs $(r,a)$ with $a\in\cO_{r,d}$ by increasing $r$ and then decreasing $a$.

\begin{corollary}
\label{cor:stable-ranking}
Fix $d\geq3$ and an integer $M\geq1$. Write $(r_1,a_1),\ldots,(r_M,a_M)$ for the first $M$ pairs in this order. For every sufficiently large $n$ and each $1\leq i\leq M$, the $i$th largest distinct value of $|\Aut(F)|$ among smooth degree-$d$ forms $F$ in $n$ variables is
\[
 d^{n-r_i}(n-r_i)!\,a_i.
\]
\end{corollary}

The paper is organized as follows. Section~\ref{sec:preliminaries} treats additive decompositions and gives a uniform bound for abelian subgroups. Sections~\ref{sec:primitive-blocks} and~\ref{sec:diagonal-stabilizers} develop the estimates for part~\textup{(i)}. Sections~\ref{sec:extremal-estimates} and~\ref{sec:prime-orders} give the sharp bounds in composite and prime degree, respectively. Section~\ref{sec:ordering} proves Corollary~\ref{cor:stable-ranking}. Appendix~\ref{sec:examples} contains the constructions and the classification.

\medskip\noindent\textbf{Acknowledgements.} The contributor thanks Shihao Wang and Zhiwei Zheng for helpful discussions.

\medskip\noindent\textbf{AI disclosure.} Large language models, primarily GPT, obtained the main results and wrote the original manuscript. The contributor guided the exploration of the problem, the simplification of the proofs, and the organization and writing of this paper. The contributor checked all of the arguments and takes full responsibility for them.

\section{Additive decompositions and a uniform bound}
\label{sec:preliminaries}

In this section we introduce additive decompositions and give a uniform bound for abelian subgroups of $\Aut(F)$ when $F$ is smooth and has no Fermat summands. For fixed $d$, let $q$ be the smallest prime divisor of $d$ and $\beta=d/q$.

\subsection{Centres and additive decompositions}

Let $F$ be a form of degree $d$ on a complex vector space $V$ of dimension $n\geq1$. A decomposition $V=\bigoplus_i V_i$ gives an \emph{additive decomposition} of $F$ if each $F_i=F|_{V_i}$ is nonzero and, for all $v_i\in V_i$,
\[
 F\Bigl(\sum_i v_i\Bigr)=\sum_i F_i(v_i).
\]

The form $F$ has a \emph{dummy variable} if it is independent of one coordinate in some linear coordinate system. If $d\geq2$, then $\mathrm dF$ vanishes along the corresponding axis, so a smooth form has no dummy variables.

Let $H_F$ be the Hessian matrix of $F$ in a basis of $V$. The \emph{centre} of $F$ \cite{Harrison} is
\[
 \cC_F=\{A\in\operatorname{End}(V^\vee): AH_F=H_FA^{\mathsf t}\}.
\]
See \cite[Eq.~(3)]{HuangLuYeZhang} for the corresponding formula on $V$.

\Needspace{8\baselineskip}
\begin{lemma}
\label{lem:maximal-splitting}
Let $d\geq3$ and let $F$ be a degree-$d$ form without dummy variables on a finite-dimensional complex vector space. Then $\cC_F$ is a commutative algebra. The additive decompositions of $F$ correspond to decompositions of the identity into nonzero orthogonal idempotents in $\cC_F$. In particular, the subspaces of the maximal additive decomposition are unique up to reordering.
\end{lemma}

\begin{proof}
Commutativity and the correspondence via dual projections follow from \cite[Proposition~2.21 and Theorem~3.7]{Kleppe}. See also \cite[Proposition~2.1]{HuangLuYeZhang}. The identity of $\cC_F$ is a sum of pairwise orthogonal primitive idempotents, unique up to reordering. The images of their transposes are the summand subspaces of the maximal additive decomposition.
\end{proof}

By uniqueness, $\Aut(F)$ permutes the summand subspaces of the maximal additive decomposition and preserves their linear equivalence classes. Write $F=\sum_{i=1}^u\sum_{j=1}^{k_i} F_{ij}$, where $i$ indexes the linear equivalence classes. For each $i,j$, choose a linear equivalence between $F_{ij}$ and $F_{i1}$. Then
\begin{equation}
 \Aut(F)\simeq\prod_{i=1}^u
 \bigl(\Aut(F_{i1})^{k_i}\rtimes S_{k_i}\bigr).
 \label{eq:wreath}
\end{equation}
Here $S_{k_i}$ permutes the factors of $\Aut(F_{i1})^{k_i}$.

\begin{corollary}
\label{cor:core}
Let $F$ be a smooth form of degree $d\geq3$ in $n\geq1$ variables. In suitable coordinates, for some $0\leq r\leq n$ we have
\[
 F=x_1^d+\cdots+x_{n-r}^d+F_0.
\]
The form $F_0$ is in the last $r$ variables, and $r$ is determined by $F$. When $r>0$, $F_0$ is smooth, has no Fermat summands, and is unique up to linear equivalence. When $r=0$, take $F_0=0$ and $\Aut(F_0)=1$. Then
\[
 \Aut(F)\simeq
 \bigl(\mu_d^{\,n-r}\rtimes S_{n-r}\bigr)\times \Aut(F_0),
\]
and
\begin{equation}
 |\Aut(F)|=d^{\,n-r}(n-r)!\,|\Aut(F_0)|.
 \label{eq:core-order}
\end{equation}
\end{corollary}

\begin{proof}
In the maximal decomposition $F=\sum_i F_i$, rescale the one-dimensional summands to $x_i^d$. For $r>0$, the remaining summands give the maximal decomposition of $F_0$, which is smooth since $\mathrm dF=\bigoplus_i\mathrm dF_i$. Lemma~\ref{lem:maximal-splitting} gives uniqueness, and \eqref{eq:wreath} gives the group formulas.
\end{proof}

\subsection{Diagonal automorphisms}

Let $D$ be the diagonal subgroup of $\Aut(F)$ in fixed coordinates. Write $F=\sum_{\alpha\in E}c_\alpha x^\alpha$, where $E$ is the \emph{support} and $c_\alpha\ne0$ for $\alpha\in E$. Let $L\subset\Z^n$ be the lattice generated by $E$. A diagonal matrix $\diag(\lambda_1,\ldots,\lambda_n)$ preserves $F$ precisely when $\prod_i\lambda_i^{\alpha_i}=1$ for every $\alpha\in E$. Thus
\begin{equation}
 D\simeq\Hom(\Z^n/L,\C^\times).
 \label{eq:character-lattice}
\end{equation}
If $D$ is finite, then $L$ has full rank and
\begin{equation}
 |D|=[\Z^n:L].
 \label{eq:diagonal-index}
\end{equation}

\subsection{Bounds for abelian subgroups}

The exact sequence in the introduction also holds for smooth binary forms. When $d\geq3$, $\operatorname{Lin}(X_F)$ acts faithfully on the $d$ points of $X_F$, so $\Aut(F)$ is finite in this case as well.

In coordinates diagonalizing an abelian subgroup $A\leq\Aut(F)$, we have $|A|\leq[\Z^n:L]$ by \eqref{eq:diagonal-index}.

For $d\geq3$, write
\begin{equation}
 \alpha_d=\frac{\sqrt{(d-1)^2+1}}d,\qquad
 \gamma_d=\sqrt{\alpha_d}.
 \label{eq:constants}
\end{equation}
Both constants are less than one. By \cite[Theorem~3.5]{YYZ}, every abelian subgroup of $\Aut(F)$ has order at most $d^n$ when $F$ is smooth and $n\geq2$.

\begin{theorem}
\label{thm:uniform-intro}
Let $F$ be a smooth form of degree $d\geq3$ in $n$ variables with no Fermat summands. Every abelian subgroup $A\leq \Aut(F)$ satisfies $|A|\leq d^n\gamma_d^n$. Moreover, $|\Aut(F)|\leq J(n)d^n\gamma_d^n$, where $J(n)$ is the complex Jordan constant. In particular, for $n\geq71$,
\begin{equation}
 |\Aut(F)|\leq d^n(n+1)!\gamma_d^n.
 \label{eq:uniform-full}
\end{equation}
\end{theorem}

\begin{proof}
Choose coordinates in which $A$ is diagonal and let $D$ be the diagonal subgroup of $\Aut(F)$. Every variable occurs in a mixed monomial, since otherwise it would be a dummy variable or give a Fermat summand.

Choose exponent vectors $\alpha_1,\ldots,\alpha_t$ of mixed monomials that form a basis of their rational span. Since $L$ has full rank by \eqref{eq:diagonal-index}, extend this to a basis $\alpha_1,\ldots,\alpha_n$ of $\Q^n$ with vectors from $E$. The supports of $\alpha_1,\ldots,\alpha_t$ cover all coordinates, since every mixed exponent vector is in their span. Thus $s_i=|\supp(\alpha_i)|\geq2$ for $i\leq t$ and $\sum_{i\leq t}s_i\geq n$.

For a nonnegative integral vector of coordinate sum $d$ and support size $s$, the Euclidean norm is largest when one entry is $d-s+1$ and the other nonzero entries are $1$. Indeed, moving one unit from another entry greater than one to a largest entry increases the norm without changing the support. For $2\leq s\leq d$,
\[
 (d-s+1)^2+s-1\leq d^2-s(d-1)\leq d^2\alpha_d^{\,s}.
\]
The middle expression minus the first is $(s-2)(d-s)$. The second inequality follows from Bernoulli's inequality applied to $\alpha_d^{\,s}=(1-2(d-1)/d^2)^{s/2}$. Hence $\|\alpha_i\|_2\leq d\gamma_d^{s_i}$ for $i\leq t$, while $\|\alpha_i\|_2\leq d$ for the remaining vectors.

Since the lattice generated by the $\alpha_i$ lies in $L$, the index $[\Z^n:L]$ is at most the absolute determinant of the matrix with rows $\alpha_i$. By \eqref{eq:diagonal-index} and Hadamard's inequality,
\[
 |A|\leq |D|\leq\prod_{i=1}^n\|\alpha_i\|_2
 \leq d^n\gamma_d^{\,\sum_{i\leq t}s_i}
 \leq d^n\gamma_d^n.
\]
Jordan's theorem gives a normal abelian subgroup $B\leq \Aut(F)$ of index at most $J(n)$. Thus $|\Aut(F)|\leq J(n)|B|$, and $J(n)=(n+1)!$ for $n\geq71$ by \cite[Theorem~A]{CollinsJordan}.
\end{proof}

\section{Primitive blocks}
\label{sec:primitive-blocks}

To improve the bound in Theorem~\ref{thm:uniform-intro} for large $n$, we use the dimensions of the primitive blocks and the permutation group on the one-dimensional blocks.

A finite group $G\leq\GL(V)$ is \emph{primitive} if it acts irreducibly and there is no decomposition $V=W_1\oplus\cdots\oplus W_s$ with $s\geq2$ and nonzero $W_i$ permuted by $G$. For $r\geq2$, write $\Xi(r)$ for the maximum of $|\Gamma/Z(\Gamma)|$ over finite primitive subgroups $\Gamma\leq\GL(r,\C)$, as in \cite[Definition~1.6]{EsserLi}.

\subsection{Decomposition and kernels}

\begin{proposition}
\label{prop:block-package}
Let $F$ be a smooth form of degree $d\geq3$ on $V$ and write $G=\Aut(F)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item There is a decomposition
\[
 V=W_1\oplus\cdots\oplus W_s
\]
into nonzero subspaces permuted by $G$ such that, for every $a$, the subgroup of $G$ preserving $W_a$ has primitive image $\Gamma_a\leq\GL(W_a)$. Call any such decomposition a \emph{primitive block decomposition}, and its summands \emph{primitive blocks}.
\item Choose a primitive block decomposition. Let $\ell$ be the number of one-dimensional blocks, $b=s-\ell$ the number of higher-dimensional blocks, and $R=\dim V-\ell$ their total dimension.

Let $H$ be the kernel of the action on the blocks and let $D\leq H$ be the subgroup acting by scalars on each block. Write $Q=G/H$ and let $Q_1\leq S_\ell$ be its image on the one-dimensional blocks. For each $a$, write $r_a=\dim W_a$ and let $K_a\triangleleft\Gamma_a$ be the image of $H$ on $W_a$.

A higher-dimensional block is \textit{active} if the image of $K_a$ in $\PGL(W_a)$ is nontrivial, and \textit{passive} otherwise. Then
\begin{equation}
 |G|\leq |D|\,|Q_1|\,b!\prod_{a\ \text{active}}\Xi(r_a),
 \qquad |D|\leq d^s.
 \label{eq:block-order}
\end{equation}
\item There is an absolute constant $A\geq1$ such that
\begin{equation}
 \Xi(r)\leq A^r r!,
 \qquad \Xi(r)\leq(r+1)!.
 \label{eq:primitive-bound}
\end{equation}
The first inequality holds for $r\geq2$, and the second for $r>12$.
\end{enumerate}
\end{proposition}

\begin{proof}
The existence in \textup{(i)} follows from \cite[Set-up~3.2]{YYZ} or \cite[Lemma~3.1]{EsserLi}.

If $\dim V=1$, then $G=\mu_d$ and \eqref{eq:block-order} holds. For $\dim V\geq2$, we use the estimates for $[G:H]$, $[H:D]$, and $|D|$ as in \cite[Lemma~3.7]{YYZ} and \cite[Theorem~3.4]{EsserLi}. The permutations of the two collections of blocks give $Q\leq Q_1\times S_b$. The action of $H$ on every line and passive block is scalar, so the map from $H$ to the product of the projective images of $K_a$ on the active blocks has kernel $D$. By Schur's lemma, the scalar subgroup of $\Gamma_a$ is its centre, so each projective image has order at most $\Xi(r_a)$. The bound $|D|\leq d^s$ is \cite[Theorem~3.5]{YYZ}, also proved in \cite[Theorem~3.3]{EsserLi}.

Part \textup{(iii)} follows from \cite[Theorem~A]{CollinsPrimitive} with $A$ enlarged for $2\leq r\leq12$.
\end{proof}

\begin{remark}
When $d\geq3$, every decomposition into primitive blocks for $\Aut(F)$ refines the maximal additive decomposition of $F$. Theorem~\ref{thm:composite-rigidity} gives indecomposable forms in $n$ variables with $n$ one-dimensional primitive blocks.
\end{remark}

Write $R_0$ for the total dimension of the passive blocks.

\begin{lemma}
\label{lem:active-fixed-free}
In the notation of Proposition~\ref{prop:block-package}, the group $H'$ acts trivially on the one-dimensional and passive blocks. On each active block $W_a$ it has image $K_a'$, and $(W_a^\vee)^{K_a'}=0$.
\end{lemma}

\begin{proof}
The image of $H'$ on $W_a$ is $K_a'$. On a line or a passive block, $K_a$ consists of scalars, so $K_a'=1$. If $W_a$ is active, then $K_a$ is not abelian, because every normal abelian subgroup of $\Gamma_a$ is scalar \cite[Lemma~1]{CollinsPrimitive}. Since $K_a'$ is normal in $\Gamma_a$, its fixed covectors form a $\Gamma_a$-invariant subspace of $W_a^\vee$. Irreducibility of $W_a^\vee$ and $K_a'\ne1$ give $(W_a^\vee)^{K_a'}=0$.
\end{proof}

\subsection{Factorial estimates for higher-dimensional blocks}

With $|D|\leq d^{\ell+b}$ in \eqref{eq:block-order}, the higher-dimensional blocks contribute the factor $d^b b!\prod_{a\ \text{active}}\Xi(r_a)$. We estimate this factor in terms of $R$.

\begin{lemma}
\label{lem:higher-block-packing}
Fix $d\geq3$. For integers $r_1,\ldots,r_b\geq2$ and $I\subseteq\{1,\ldots,b\}$, write $R=\sum_i r_i$. There is a constant $B_d$ such that
\begin{equation}
 d^b b!\prod_{i\in I}\Xi(r_i)\leq B_d(R+1)!.
 \label{eq:higher-block-packing}
\end{equation}
The left side is $1$ if $b=0$ and $O_d((R-1)!)$ if $b\geq2$.
\end{lemma}

\begin{proof}
For nonnegative integers $x,y$,
\[
 \frac{(x+3)!(y+3)!}{(x+y+3)!}
 =6\prod_{k=4}^{x+3}\frac{k}{y+k}\leq6.
\]
Iterating this inequality gives $\prod_i(r_i+1)!\leq6^{b-1}(R-2b+3)!$. For $b\geq2$, the ratio $(R-2b+3)!/(R-1)!$ is nonincreasing in $R\geq2b$. Thus, for each $C>0$,
\[
 \frac{C^b b!\prod_i(r_i+1)!}{(R-1)!}
 \leq a_b(C):=\frac{(6C)^b b!}{(2b-1)!}.
\]
Since $(2b-1)!/b!\geq b^{b-1}$, we have $a_b(C)\leq b(6C/b)^b\to0$. With $B(C)=\sup_{b\geq2}a_b(C)$, we obtain, for $b\geq2$,
\begin{equation}
 C^b b!\prod_{i=1}^b(r_i+1)!\leq B(C)(R-1)!.
 \label{eq:factorial-packing}
\end{equation}

Choose $K\geq1$ so that $\Xi(r)\leq K(r+1)!$ for all $r\geq2$, using \eqref{eq:primitive-bound}. For $b\geq2$, the left side of \eqref{eq:higher-block-packing} is at most $B(dK)(R-1)!$ by \eqref{eq:factorial-packing} with $C=dK$. For $b=1$ the left side is at most $dK(R+1)!$, so \eqref{eq:higher-block-packing} holds with $B_d=\max\{1,dK,B(dK)\}$.
\end{proof}

Applying Lemma~\ref{lem:higher-block-packing} in \eqref{eq:block-order}, with $n=\ell+R$, gives
\begin{equation}
 |G|\leq B_d d^\ell |Q_1|(R+1)!
 \leq B_d d^\ell\ell!(R+1)!.
 \label{eq:coarse-block}
\end{equation}
In particular,
\begin{equation}
 \frac{|G|}{(n+1)!}
 \leq B_d\frac{d^\ell}{\binom{n+1}{\ell}}.
 \label{eq:prime-small-linear-part}
\end{equation}

\subsection{Consequences of a factorial lower bound}

Suppose $|G|\geq c n!$ for some $c>0$. If $\ell\geq1$, then $\ell!(R+1)!\leq n!$, so \eqref{eq:coarse-block} gives
\begin{equation}
 [S_\ell:Q_1]\leq (B_d/c)d^\ell\leq B^\ell,
 \qquad B=d\max\{1,B_d/c\}.
 \label{eq:index-from-composite-countersequence}
\end{equation}

\begin{lemma}
\label{lem:factorial-reduction}
Fix $d\geq3$. Consider smooth degree-$d$ forms $F$ without Fermat summands in $n$ variables along a sequence with $n\to\infty$. If $|\Aut(F)|\geq c n!$ for a fixed $c>0$, then $b=o(n)$ and $R_0=o(n)$ in the notation of Proposition~\ref{prop:block-package}.
\end{lemma}

\begin{proof}
By \eqref{eq:block-order} and \eqref{eq:primitive-bound},
\[
 |G|\leq A_0^n\ell!b!\prod_{a\ \text{active}}r_a!
\]
for a constant $A_0$ depending only on $d$.

Suppose $b\geq\varepsilon n$ along a subsequence for some fixed $\varepsilon>0$. Choose $K\geq1$ with $\Xi(r)\leq K(r+1)!$ for $r\geq2$. Using the estimate defining $a_b(C)$ with $C=dK$ in \eqref{eq:block-order} gives
\[
 \frac{|G|}{n!}\leq d^\ell a_b(dK)
 \leq d^n b(6dK/b)^b\longrightarrow0.
\]
Here $\ell!(R-1)!\leq n!$. This contradicts the lower bound, so $b=o(n)$.

If $R_0\geq\varepsilon n$ along a subsequence, then $\ell+b+\sum_{a\ \text{active}}r_a=n+b-R_0\leq(1-\varepsilon/2)n$ for large $n$. Thus
\begin{equation}
 \frac{|G|}{n!}\leq A_0^n\frac{\lfloor(1-\varepsilon/2)n\rfloor!}{n!}\longrightarrow0,
 \label{eq:factorial-defect}
\end{equation}
since the denominator after cancellation has at least $\varepsilon n/2$ factors of size at least $(1-\varepsilon/2)n$. This contradicts the lower bound, so $R_0=o(n)$.
\end{proof}

\section{Scalar and permutation bounds}
\label{sec:diagonal-stabilizers}

In this section we use the alternating supporting partition of $Q_1$ to estimate $|D|$ and $|Q_1|$ when $[S_\ell:Q_1]\leq B^\ell$ as in \eqref{eq:index-from-composite-countersequence}.

\subsection{Alternating supporting partitions}

For an integer $m\geq0$, write $[m]=\{1,\ldots,m\}$. For $\Omega\subseteq[m]$, let $S_\Omega$ and $A_\Omega$ be the symmetric and alternating groups supported on $\Omega$. A partition $\cP$ of $[m]$ is an \emph{alternating supporting partition} of $Q\leq S_m$ if the product of the $S_\Omega$ for $|\Omega|<5$ and the $A_\Omega$ for $|\Omega|\geq5$ is contained in $Q$. Pago showed that there is a unique coarsest such partition $\SPA(Q)$, in the sense that every alternating supporting partition of $Q$ refines it. Pago also shows that $Q$ preserves $\SPA(Q)$, so
\begin{equation}
 \prod_{\substack{\Omega\in\SPA(Q)\\|\Omega|<5}}S_\Omega
 \times
 \prod_{\substack{\Omega\in\SPA(Q)\\|\Omega|\geq5}}A_\Omega
 \leq Q\leq\Stab(\SPA(Q)).
 \label{eq:spa-sandwich}
\end{equation}
Here $\Stab(\SPA(Q))$ is the subgroup of $S_m$ preserving the partition. See \cite[Definition~4.2.7 and Lemmas~4.2.8, 4.2.10]{Pago}.

\begin{lemma}
\label{lem:large-alternating-parts}
Let $m_j\to\infty$ and let $Q_j\leq S_{m_j}$ satisfy $[S_{m_j}:Q_j]\leq B^{m_j}$ for some fixed $B\geq1$. Write $\cP_j=\SPA(Q_j)$.
For any integers $u_j\geq2$ with $u_j=o(m_j)$, the parts of size at most $u_j$ contain $o(m_j)$ points. In particular, $|\cP_j|=o(m_j)$.
\end{lemma}

\begin{proof}
Fix such a sequence $u_j$, and let $\Delta_j$ be the union of the parts of size at most $u_j$. Suppose that $t_j=|\Delta_j|\geq c m_j$ along a subsequence for some $c>0$. Pass to a further subsequence on which $t_j$ is strictly increasing. Let $H_j\leq S_{\Delta_j}$ be the group induced on $\Delta_j$ by the elements of $Q_j$ fixing $[m_j]\setminus\Delta_j$ pointwise. Since $\Delta_j$ is $Q_j$-invariant, $|Q_j|\leq |H_j|(m_j-t_j)!$. Thus
\[
 [S_{\Delta_j}:H_j]\leq\frac{[S_{m_j}:Q_j]}{\binom{m_j}{t_j}}\leq (B^{1/c})^{t_j}.
\]
Identify $S_{\Delta_j}$ with $S_{t_j}$ and index the groups $H_j$ by $t_j$, taking $S_t$ for the missing indices $t$. With $k=\max\{1,\lceil c^{-1}\log_2B\rceil\}$ in \cite[Lemma~4.3.8]{Pago}, there are $c'>0$ and, for all sufficiently large $j$, subsets $\Lambda_j\subseteq\Delta_j$ with $|\Lambda_j|\geq c't_j$ and $A_{\Lambda_j}\leq H_j$. Extending by the identity outside $\Delta_j$ gives $A_{\Lambda_j}\leq Q_j$.

Since $u_j=o(m_j)$, eventually $|\Lambda_j|>u_j$ and $|\Lambda_j|\geq5$. The partition consisting of $\Lambda_j$ and the singletons outside it is an alternating supporting partition of $Q_j$. Since this partition refines $\cP_j$, the part of $\cP_j$ containing $\Lambda_j$ lies in $\Delta_j$, contradicting $|\Lambda_j|>u_j$.

Take $u_j=\max\{2,\lfloor\sqrt{m_j}\rfloor\}$. Then there are $o(m_j)$ parts of size at most $u_j$ and at most $m_j/u_j=o(m_j)$ larger parts.
\end{proof}

\subsection{Large parts of the supporting partition}

Fix $d\geq3$. Let $F_j$ be smooth degree-$d$ forms without Fermat summands in $n_j$ variables, with $n_j\to\infty$. For $G_j=\Aut(F_j)$, use the notation of Proposition~\ref{prop:block-package} with subscript $j$. Suppose that for fixed $\delta>0$ and $B\geq1$,
\begin{equation}
 b_j=o(n_j),\quad R_{0,j}=o(n_j),\quad
 \ell_j\geq\delta n_j,\quad
 [S_{\ell_j}:Q_{1,j}]\leq B^{\ell_j}.
 \label{eq:standing-sequence}
\end{equation}
Number the blocks so that $W_1,\ldots,W_{\ell_j}$ are the one-dimensional blocks. We suppress the subscript $j$ in the local arguments below.

In $\SPA(Q_1)$, let $s_0$ be the number of points in parts of size less than $d+2$, and let $a$ be the number of parts of size at least $d+2$. Lemma~\ref{lem:large-alternating-parts} gives $s_0=o(\ell)$ and $a=o(\ell)$. Write
\begin{equation}
 u=a+s_0+R_0+b+d+2.
 \label{eq:cutoff}
\end{equation}
Call a part $\Omega$ \emph{large} if $|\Omega|>u$, and write $U_\Omega$ for the sum of the lines labelled by $\Omega$. By \eqref{eq:standing-sequence}, $u=o(\ell)$, so Lemma~\ref{lem:large-alternating-parts} gives
\begin{equation}
 \sum_{\Omega\ \text{not large}}|\Omega|=o(\ell).
 \label{eq:good-cover}
\end{equation}
Write
\begin{equation}
 M=\sum_{\Omega\ \text{large}}|\Omega|,
 \qquad r=\ell-M,\qquad
 g=\#\{\Omega:\Omega\text{ is large}\}.
 \label{eq:good-parameters}
\end{equation}
By \eqref{eq:good-cover} and $g\leq a$,
\begin{equation}
 r=o(\ell),\qquad g=o(\ell).
 \label{eq:good-parameters-small}
\end{equation}

\begin{lemma}
\label{lem:internal-term}
For every large part $\Omega$, the restriction $F|_{U_\Omega}$ is nonzero.
\end{lemma}

\begin{proof}
Suppose $F|_{U_\Omega}=0$. For every $x\in U_\Omega$, $\mathrm dF_x$ vanishes on $U_\Omega$. Thus we have a polynomial map
\[
 U_\Omega\longrightarrow (V/U_\Omega)^\vee,\qquad
 x\longmapsto \mathrm dF_x.
\]
Since $H'$ fixes $U_\Omega$ pointwise, Lemma~\ref{lem:active-fixed-free} gives $\mathrm dF_x|_{W_a}=0$ on every active block. The sum of the passive blocks and the lines in parts of size less than $d+2$ has dimension $R_0+s_0$.

Let $\Pi\ne\Omega$ be a part of size at least $d+2$, and let $G(\Pi)$ be the preimage of $A_\Pi$ under $G\to Q_1$. The group $G(\Pi)$ acts by scalars on each one-dimensional block in $U_\Omega$, so $G(\Pi)'$ fixes $U_\Omega$ pointwise. Since $A_\Pi$ is perfect, $G(\Pi)'$ maps onto $A_\Pi$ and permutes the one-dimensional blocks in $U_\Pi$ transitively. An invariant covector on $U_\Pi$ is determined by its restriction to one of these blocks, so $\dim (U_\Pi^\vee)^{G(\Pi)'}\leq1$. For $x\in U_\Omega$, the restriction $\mathrm dF_x|_{U_\Pi}$ lies in this space because $G(\Pi)'$ fixes $x$.

The map $x\mapsto\mathrm dF_x$ therefore takes values in a subspace of dimension at most $R_0+s_0+a-1<|\Omega|$. In a basis of that subspace its components are homogeneous of degree $d-1$. By the projective dimension theorem these components have a common zero in $\Pp(U_\Omega)$, where all derivatives of $F$ vanish.
\end{proof}

\begin{lemma}
\label{lem:pure-lift}
For every large part $\Omega$,
\[
 A_\Omega\times1\leq Q\leq Q_1\times S_b,
\]
where the second component acts on the higher-dimensional blocks.
\end{lemma}

\begin{proof}
The subgroup $Q\cap(A_\Omega\times S_b)$ projects onto $A_\Omega$ by \eqref{eq:spa-sandwich}. Its projection to $S_b$ has a nontrivial kernel, since $|\Omega|>u\geq b+d+2$ gives $|A_\Omega|=|\Omega|!/2>b!$. The first projection of the kernel is a nontrivial normal subgroup of the simple group $A_\Omega$. Thus the kernel is $A_\Omega\times1$.
\end{proof}

\subsection{The lattice of block multidegrees}

Decompose $F$ into components homogeneous in each block. Let $E\subseteq\Z_{\geq0}^s$ consist of the \emph{block multidegrees} of the nonzero components, and write $L=\langle E\rangle_{\Z}$. Each $\alpha\in E$ has coordinate sum $d$.

A tuple of block scalars $(\lambda_a)$ multiplies the component of multidegree $\alpha$ by $\prod_a\lambda_a^{\alpha_a}$. As in \eqref{eq:character-lattice}, $D$ is isomorphic to the character group of $\Z^s/L$. Since $D$ is finite, $L$ has full rank and
\begin{equation}
 |D|=[\Z^s:L].
 \label{eq:block-diagonal-index}
\end{equation}

For a finite coordinate set $\Omega$, let
\[
 \mathsf A_\Omega=\left\{z\in\Z^\Omega:\sum_{i\in\Omega}z_i=0\right\}.
\]
We embed this lattice in a larger coordinate lattice by extending vectors by zero outside $\Omega$.

\begin{lemma}
\label{lem:local-divisor}
For each large part $\Omega$, write
\[
 h_\Omega=\gcd\{\alpha_i-\alpha_k:\alpha\in E,\ i,k\in\Omega\}.
\]
Then
\begin{equation}
 h_\Omega\mathsf A_\Omega\subseteq L,\qquad
 1\leq h_\Omega<d,\qquad h_\Omega\mid d,\qquad
 h_\Omega\leq\beta.
 \label{eq:local-divisor}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:pure-lift}, each $\sigma\in A_\Omega$ lifts to an element of $G$ whose permutation of the blocks is $\sigma$ on $\Omega$ and trivial elsewhere. Hence $E$ is $A_\Omega$-invariant. Each $\alpha\in E$ has at least two zero coordinates on $\Omega$ because $|\Omega|\geq d+2$. Thus $h_\Omega$ is the gcd of the entries $\alpha_i$ for $\alpha\in E$ and $i\in\Omega$. If $\alpha_i\ne0$, choose distinct $j,k\in\Omega$ with $\alpha_j=\alpha_k=0$. The cycle $(i\ j\ k)$ gives $\alpha_i(e_j-e_i)\in L$. Since $L$ is $A_\Omega$-invariant and $A_\Omega$ is doubly transitive, $\alpha_i\mathsf A_\Omega\subseteq L$. Taking integer linear combinations gives $h_\Omega\mathsf A_\Omega\subseteq L$.

By Lemma~\ref{lem:internal-term}, some $\alpha\in E$ is supported on $\Omega$. Its entries sum to $d$, so $h_\Omega>0$ and $h_\Omega\mid d$. If $h_\Omega=d$, every monomial involving $x_i$ with $i\in\Omega$ is $x_i^d$. Since $F|_{U_\Omega}\ne0$, some $x_i^d$ with $i\in\Omega$ occurs and gives a Fermat summand. Therefore $h_\Omega$ is a proper divisor of $d$ and $h_\Omega\leq\beta=d/q$.
\end{proof}

\begin{lemma}
\label{lem:multi-root}
Let $L\subseteq\Z^s$ be a full-rank lattice generated by nonnegative vectors with coordinate sum $d\geq1$. Let $\Omega_1,\ldots,\Omega_g$ be disjoint nonempty subsets of $[s]$, and suppose $h_i\mathsf A_{\Omega_i}\subseteq L$ for positive integers $h_i$. If $t=s-\sum_i(|\Omega_i|-1)$, then
\[
 [\Z^s:L]\leq d^t\prod_i h_i^{|\Omega_i|-1}.
\]
\end{lemma}

\begin{proof}
Write $K=\bigoplus_i h_i\mathsf A_{\Omega_i}$. Summing the coordinates on each $\Omega_i$ and keeping the coordinates outside their union defines a surjection $\pi:\Z^s\to\Z^t$ with kernel $\bigoplus_i\mathsf A_{\Omega_i}$. Since $K\subseteq L\cap\ker\pi$,
\[
 [\Z^s:L]
 =[\Z^t:\pi(L)]\,[\ker\pi:L\cap\ker\pi]
 \leq [\Z^t:\pi(L)]\prod_i h_i^{|\Omega_i|-1}.
\]
The images of the generators of $L$ have nonnegative entries summing to $d$, so their Euclidean norms are at most $d$. Since $\pi(L)$ has full rank, choose $t$ linearly independent images. The absolute determinant of the matrix with these rows is at least $[\Z^t:\pi(L)]$ and at most $d^t$ by Hadamard's inequality.
\end{proof}

Apply Lemma~\ref{lem:multi-root} to the large parts, with $t=s-(M-g)=b+r+g$. Equations \eqref{eq:block-diagonal-index} and \eqref{eq:local-divisor} give
\begin{equation}
 |D|\leq d^{b+r+g}\beta^{M-g}=d^bq^{r+g}\beta^\ell.
 \label{eq:diagonal-sharp}
\end{equation}

\subsection{Permutation index and group order}

To combine \eqref{eq:diagonal-sharp} with \eqref{eq:block-order}, we compare $q^{r+g}$ with $[S_\ell:Q_1]$.

\begin{lemma}
\label{lem:partition-charge}
Under \eqref{eq:standing-sequence}, for all sufficiently large $j$,
\begin{equation}
 q^{r_j+g_j}|Q_{1,j}|\leq q\ell_j!.
 \label{eq:partition-charge}
\end{equation}
\end{lemma}

\begin{proof}
Let $m_1,\ldots,m_g$ be the sizes of the large parts and let $\nu_k$ count those of size $k$. Since $Q_1$ preserves the partition and part sizes, the union of the large parts is $Q_1$-invariant. Hence
\begin{equation}
 [S_\ell:Q_1]\geq
 \binom{\ell}{r}\frac{M!}{\prod_i m_i!\prod_k\nu_k!}.
 \label{eq:partition-index-lower}
\end{equation}
Since $M/\ell\to1$, we have $g\geq1$ for large $j$. Iterating $x!y!\leq(x+y-1)!$ gives $\prod_i m_i!\leq(M-g+1)!$, and $\prod_k\nu_k!\leq g!$. The factorial quotient in \eqref{eq:partition-index-lower} is therefore at least $\binom M{g-1}/g$. Using $\binom nk\geq (n/(k+1))^k$ and $g\leq2^{g-1}$ gives
\begin{equation}
 \frac{[S_\ell:Q_1]}{q^{r+g-1}}\geq
 \left(\frac{\ell}{q(r+1)}\right)^r
 \left(\frac{M}{2qg}\right)^{g-1}.
 \label{eq:partition-index-normalized}
\end{equation}
Both bases tend to infinity by $r=o(\ell)$ and $g=o(M)$, so the product is eventually at least one.
\end{proof}

Equations \eqref{eq:block-order}, \eqref{eq:diagonal-sharp}, and \eqref{eq:partition-charge} give, for all sufficiently large $j$,
\begin{equation}
 \begin{split}
 |G_j|
 &\leq q\beta^{\ell_j}\ell_j!
   \left(d^{b_j}b_j!\prod_{a\ \text{active}}\Xi(r_{a,j})\right)\\
 &\leq qB_d\beta^{\ell_j}\ell_j!(R_j+1)!.
 \end{split}
 \label{eq:master-estimate}
\end{equation}
If every block is one-dimensional, the factor in parentheses is $1$.

\subsection{Bounds in all degrees}

For $n\geq3$, Proposition~\ref{prop:model-family} gives a smooth indecomposable form $\Phi_{n,d}$ with a monomial subgroup of order $q\beta^n n!$. Hence
\begin{equation}
 M_{n,d}^{\mathrm{ind}}\geq |\Aut(\Phi_{n,d})|\geq q\beta^n n!.
 \label{eq:model-lower}
\end{equation}

\begin{proposition}
\label{prop:all-degree-upper}
For each $d\geq3$, there is a constant $C_d$ such that $M_{n,d}\leq C_d(n+1)!\beta^n$ for every $n\geq3$.
\end{proposition}

\begin{proof}
Suppose there are smooth forms $F_j$ without Fermat summands in $n_j$ variables, with $G_j=\Aut(F_j)$, such that
\[
 \eta_j=\frac{|G_j|}{(n_j+1)!\beta^{n_j}}\longrightarrow\infty.
\]
By \eqref{eq:coarse-block}, $\eta_j\leq B_d q^{n_j}$, so $n_j\to\infty$. For large $j$, we have $|G_j|\geq n_j!$. Lemma~\ref{lem:factorial-reduction} then gives $b_j=o(n_j)$ and $R_{0,j}=o(n_j)$. If $1\leq\ell_j\leq(n_j+1)/d$, then
\[
 \binom{n_j+1}{\ell_j}\geq
 \left(\frac{n_j+1}{\ell_j}\right)^{\ell_j}\geq d^{\ell_j}.
\]
The inequality $\binom{n_j+1}{\ell_j}\geq d^{\ell_j}$ also holds for $\ell_j=0$. Equation \eqref{eq:prime-small-linear-part} gives $\eta_j\leq B_d$ in both cases. Consequently $\ell_j>(n_j+1)/d$ for all sufficiently large $j$.

By \eqref{eq:index-from-composite-countersequence}, $[S_{\ell_j}:Q_{1,j}]\leq B^{\ell_j}$ for a fixed $B$. Thus \eqref{eq:standing-sequence} holds, and \eqref{eq:master-estimate} gives $\eta_j\leq qB_d$, contradicting $\eta_j\to\infty$.
\end{proof}

\section{Composite degree}
\label{sec:extremal-estimates}

In this section we show that the lower bound \eqref{eq:model-lower} is sharp in composite degree.

\begin{proposition}
\label{prop:composite-large-orders}
Fix a composite degree $d$. For all sufficiently large $n$, let $F$ be a smooth degree-$d$ form in $n$ variables without Fermat summands. Suppose that $|\Aut(F)|\geq q\beta^n n!$. Then
\[
 |\Aut(F)|=q\beta^n n!.
\]
Moreover, every primitive block decomposition of $\Aut(F)$ consists of one-dimensional blocks.
\end{proposition}

\begin{proof}
Let $F_j$ satisfy the hypotheses in $n_j$ variables, where $n_j\to\infty$. Choose an arbitrary primitive block decomposition for each $G_j=\Aut(F_j)$. Then
\begin{equation}
 |G_j|\geq q\beta^{n_j}n_j!.
 \label{eq:composite-countersequence}
\end{equation}
By Lemma~\ref{lem:factorial-reduction}, $b_j=o(n_j)$ and $R_{0,j}=o(n_j)$. Since $\ell_j!(R_j+1)!/n_j!\leq R_j+1\leq n_j+1$, equations \eqref{eq:coarse-block} and \eqref{eq:composite-countersequence} give
\begin{equation}
 q\beta^{n_j}\leq B_d(n_j+1)d^{\ell_j}.
 \label{eq:coarse-composite-ratio}
\end{equation}
Taking logarithms gives $\ell_j\geq\delta n_j$ for all sufficiently large $j$, where $\delta=(\log\beta)/(2\log d)>0$.

Since $|G_j|\geq n_j!$, \eqref{eq:index-from-composite-countersequence} gives the index bound in \eqref{eq:standing-sequence}. If $R_j>0$, then $1\leq R_j\leq n_j-1$ and \eqref{eq:master-estimate} gives
\begin{equation}
 \frac{|G_j|}{n_j!\beta^{n_j}}
 \leq qB_d\frac{R_j+1}{\binom{n_j}{R_j}\beta^{R_j}}
 \leq \frac{qB_d}{n_j}.
 \label{eq:composite-final-ratio}
\end{equation}
This contradicts \eqref{eq:composite-countersequence} for large $j$. Hence $R_j=0$ eventually, and the first line of \eqref{eq:master-estimate} gives $|G_j|\leq q\beta^{n_j}n_j!$. Equation \eqref{eq:composite-countersequence} gives the reverse inequality.
\end{proof}

\section{Prime degree}
\label{sec:prime-orders}

In this section we relate the maximum order in prime degree to the existence of a smooth $S_{n+1}$-invariant form on the standard hyperplane.

\subsection{Invariant forms on the standard hyperplane}

For $n\geq2$, let $V_n=\{y\in\C^{n+1}:\sum_i y_i=0\}$. Permuting coordinates gives the faithful standard representation of $S_{n+1}$ on $V_n$. Its image intersects $\C^\times I_{V_n}$ in $\{I_{V_n}\}$ because $S_{n+1}$ has trivial centre. Thus a smooth $S_{n+1}$-invariant form $F$ of degree $d$ on $V_n$ satisfies $|\Aut(F)|\geq d(n+1)!$.

\begin{lemma}
\label{lem:standard-indecomposable}
Let $n\geq4$ and $d\geq3$. Every smooth degree-$d$ form on $V_n$ preserved by $A_{n+1}$ in the standard representation is indecomposable.
\end{lemma}

\begin{proof}
The group $A_{n+1}$ permutes the $t$ summands of the maximal additive decomposition. Since $t\leq n$, we have $|A_{n+1}|>t!$. By simplicity, $A_{n+1}$ preserves each summand subspace. The irreducibility of $V_n$ as an $A_{n+1}$-representation gives $t=1$.
\end{proof}

\begin{lemma}
\label{lem:alternating-symmetric}
Let $n\geq2$. If $d<n(n+1)/2$, every $A_{n+1}$-invariant degree-$d$ form on $V_n$ is $S_{n+1}$-invariant.
\end{lemma}

\begin{proof}
Let $\widetilde F$ be the average over $A_{n+1}$ of a homogeneous extension of $F$ to $\C^{n+1}$. Fix a transposition $\tau$. The difference $\widetilde F-\widetilde F\circ\tau$ is alternating, so it vanishes on each hyperplane $y_i=y_j$ and is divisible by $\prod_{i<j}(y_i-y_j)$. The product has degree $n(n+1)/2>d$, so the difference is zero. Thus $\widetilde F$ is symmetric, as is its restriction to $V_n$.
\end{proof}

\Needspace{10\baselineskip}
\begin{proposition}
\label{prop:symmetric-existence}
Let $n\geq2$ and $d\geq2$. There is a smooth $S_{n+1}$-invariant form of degree $d$ on $V_n$ if and only if $\gcd(n+1,d-1)=1$.
\end{proposition}

Ch\^enevert states this criterion for $n\geq3$ \cite[Theorem~2.6]{Chenevert}.

\begin{proof}
Write $N=n+1$ and $m=d-1$. Suppose a prime $\ell$ divides both $N$ and $m$. Write $N=a\ell$ and choose a primitive $\ell$-th root of unity $\zeta$. Let $v$ have $a$ coordinates equal to $\zeta^j$ for each $0\leq j<\ell$. Then $v$ lies in $V_n$.

For an $S_{n+1}$-invariant form $F$ on $V_n$, the differential $\mathrm dF_v$ is fixed by the group $(S_a)^\ell$ of permutations among equal coordinates. Choose a permutation $\tau$ that cycles the coordinate classes and satisfies $\tau v=\zeta v$. Since $\zeta^m=1$, homogeneity and invariance give $\mathrm dF_v\circ\tau=\mathrm dF_{\tau v}\circ\tau=\mathrm dF_v$. The group generated by $(S_a)^\ell$ and $\tau$ is transitive on the coordinates and has no nonzero fixed covector on $V_n$. Hence $\mathrm dF_v=0$. Euler's identity gives $F(v)=0$, so $[v]$ is singular on $X_F$.

The converse follows from Proposition~\ref{prop:symmetric-construction}.
\end{proof}

\subsection{Nonprimitive automorphism groups}

We take $d\geq3$ prime in this and the following subsection, so $q=d$ and $\beta=1$.

\begin{lemma}
\label{lem:one-linear-block}
Let $F$ be a smooth form of prime degree $d\geq3$ without Fermat summands. If a primitive block decomposition of $\Aut(F)$ consists of a line and an active block, then $D=\mu_d$.
\end{lemma}

\begin{proof}
Use coordinates $(x,w)$ on the line and the active block $W$. Since $H'$ fixes $x$ and preserves $F$, the coefficient of $x^{d-1}$ lies in $(W^\vee)^{H'}=0$ by Lemma~\ref{lem:active-fixed-free}. If the coefficient of $x^d$ also vanished, $[1:0]$ would be singular.

If $F|_W=0$, write $F=xP$. Since $\dim W>1$ and $P$ is homogeneous of degree $d-1$, the restriction $P|_W$ has a zero in $\Pp(W)$. At that point $x=P=0$, so $\mathrm dF=0$, contradicting smoothness. Since $F$ has no Fermat summands, it has a nonzero component of bidegree $(k,d-k)$ with $0<k<d$. An element of $D$ with scalars $(\lambda,\mu)$ on the two blocks therefore satisfies
\[
 \lambda^d=\mu^d=1,\qquad (\lambda/\mu)^k=1.
\]
Since $d$ is prime, $\lambda=\mu$. Thus $D=\mu_d$, as the scalars in $\mu_d$ preserve $F$.
\end{proof}

\begin{proposition}
\label{prop:nonprimitive}
Fix a prime $d\geq3$. For all sufficiently large $n$, let $F$ be a smooth degree-$d$ form in $n$ variables without Fermat summands, with $G=\Aut(F)$ nonprimitive. Then $|G|\leq dn!$. If $|G|=dn!$, every primitive block decomposition of $G$ is of one of the following types.
\begin{enumerate}[label=\textup{(\roman*)}]
\item All blocks are one-dimensional.
\item There are two blocks, a line and an active block of dimension $n-1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose the assertion fails along a sequence with $n\to\infty$. Then $|G|\geq dn!$. Use the notation of Proposition~\ref{prop:block-package} for a decomposition with more than one block. If $|G|=dn!$, choose a decomposition of neither type in the statement. By Lemma~\ref{lem:factorial-reduction}, $b=o(n)$ and $R_0=o(n)$. Pass to a subsequence on which either $\ell=o(n)$ or $\ell\geq\delta n$ for some fixed $\delta>0$.

Suppose first that $\ell=o(n)$. For $\ell\geq2$, \eqref{eq:coarse-block} gives
\[
 \frac{|G|}{n!}\leq B_d\, a_n(\ell),
 \qquad
 a_n(k)=d^k\frac{k!(n-k+1)!}{n!}.
\]
The ratio $a_n(k+1)/a_n(k)=d(k+1)/(n-k+1)$ is less than one for $2\leq k<\ell$ when $n$ is large. It follows that $a_n(\ell)\leq a_n(2)=2d^2/n$, contrary to $|G|\geq dn!$.

If $\ell\leq1$ and $b\geq2$, \eqref{eq:block-order} and the $b\geq2$ bound in Lemma~\ref{lem:higher-block-packing} give $|G|=O_d((R-1)!)=O_d((n-1)!)$, again contrary to $|G|\geq dn!$.

Since the decomposition has more than one block, $\ell=b=1$. A passive block would give $|G|\leq d^2$, contradicting $|G|\geq dn!$ for large $n$. The block of dimension $n-1$ is therefore active, and $D=\mu_d$ by Lemma~\ref{lem:one-linear-block}. Equations \eqref{eq:block-order} and \eqref{eq:primitive-bound} give $|G|\leq d\,\Xi(n-1)\leq dn!$ for $n-1>12$.

Suppose instead that $\ell\geq\delta n$. By \eqref{eq:index-from-composite-countersequence}, the sequence satisfies the index bound in \eqref{eq:standing-sequence}. If $R>0$, then $R\geq2$ and $\ell\geq2$ for large $n$. The second line of \eqref{eq:master-estimate} gives
\[
 \frac{|G|}{dn!}\leq B_d\frac{R+1}{\binom n\ell}
 \leq B_d\frac{n+1}{\binom n2}\longrightarrow0.
\]
Thus $R=0$ for large $n$, and the first line of \eqref{eq:master-estimate} gives $|G|\leq dn!$. Both cases contradict the choice of the sequence.
\end{proof}

\subsection{Primitive automorphism groups}

If $\Aut(F)$ is primitive, Schur's lemma gives $Z(\Aut(F))=\mu_d$. Equation \eqref{eq:primitive-bound} gives $|\Aut(F)|\leq d(n+1)!$ when $n>12$. Together with Proposition~\ref{prop:nonprimitive}, this gives, for all sufficiently large $n$,
\begin{equation}
 M_{n,d}\leq d(n+1)!.
 \label{eq:prime-upper}
\end{equation}

\begin{lemma}
\label{lem:primitive-gap}
There is an absolute integer $r_0$ such that if $r\geq r_0$ and $\Gamma\leq\GL(r,\C)$ is finite and primitive with $|\Gamma/Z(\Gamma)|\geq r!$, then $\Gamma$ contains a normal subgroup isomorphic to $A_{r+1}$ acting by the standard representation.
\end{lemma}

\begin{proof}
Let $E$ be the central product of the components and quasicomponents of $\Gamma$ in \cite[Theorem~5 and p.~765]{CollinsPrimitive}. Each component is quasisimple. For a prime $p$, the largest normal $p$-subgroup of $\Gamma$ is a \emph{quasicomponent} when it is noncyclic. By primitivity, $\C^r$ is isomorphic as an $E$-module to $W^{\oplus(r/m)}$, where $W$ is irreducible of dimension $m$ and $m\mid r$. Since $E$ acts faithfully on $\C^r$, it acts faithfully on $W$.

Let $E_1,\ldots,E_s$ be the factors of this central product. If $s=0$, then the generalized Fitting subgroup of $\Gamma$ is $Z(\Gamma)$. The self-centralizing property of the generalized Fitting subgroup would give $\Gamma=Z(\Gamma)$, contrary to primitivity for $r>1$. Thus $s\geq1$. The representation on $W$ is a tensor product of irreducible representations of the $E_i$. Their degrees $a_i$ satisfy $m=\prod_i a_i$. Each factor representation is faithful, since its kernel would act trivially on $W$, so $a_i\geq2$.

For a component, write
\[
 c_i=|E_i/Z(E_i)|\,|\operatorname{Out}_c(E_i)|,
\]
where $\operatorname{Out}_c(E_i)$ is the subgroup of outer automorphisms represented by automorphisms acting trivially on $Z(E_i)$. For a quasicomponent, write $|E_i/Z(E_i)|=p^{2t}$. Then $a_i\geq p^t$ and we take $c_i=p^{2t}|\operatorname{Sp}_{2t}(p)|$. By \cite[Theorem~5]{CollinsPrimitive},
\begin{equation}
 |\Gamma/Z(\Gamma)|\leq s!\prod_{i=1}^s c_i.
 \label{eq:component-bound}
\end{equation}
Collins's bounds \cite[Theorems~6 and~9]{CollinsPrimitive} give $c_i\leq A(a_i+1)!$ for an absolute constant $A$ chosen to cover the finitely many exceptions in small degrees.

If $s\geq2$, replace pairs of integers $a_i$ by their products until two integers $a,b\geq2$ remain. The sum cannot decrease, so $\sum_i a_i\leq a+b\leq ab/2+2=m/2+2$. Also $s\leq\log_2 m$. Hence
\[
 \log|\Gamma/Z(\Gamma)|
 \leq \log(s!)+s\log A+\sum_i\log((a_i+1)!)
 \leq \left(\frac r2+O(\log r)\right)\log(r+1).
\]
The implied constant is absolute, so the right-hand side is less than $\log(r!)$ for all sufficiently large $r$. If $s=1$ and $m<r$, then $m\leq r/2$, and $A(m+1)!<r!$ for large $r$. We conclude that $s=1$ and $a_1=m=r$.

For a quasicomponent, the symplectic order formula gives $c_1\leq p^{2t^2+3t}$. For a component with simple quotient $S$ of Lie type of rank $k$ over a field of size $u$, the bounds in \cite[pp.~769--770]{CollinsPrimitive} give $k\log u=O(\log r)$ and $\log|\Aut(S)|=O(k^2\log u)$ with absolute constants. The faithful representation of the component induces a faithful projective representation of $S$, so the degree bounds apply. In both cases $\log c_1=O((\log r)^2)$, using $\log p,\log u\geq\log2$. If the simple quotient of $E_1$ is sporadic or among the small exceptions, $c_1=O(1)$. In each of these cases, $c_1<r!$ for sufficiently large $r$.

Thus $E_1$ is a component with simple quotient $A_t$. Since $c_1\geq r!$, the bounded cases $t<12$ are excluded for sufficiently large $r$. Then $c_1\leq|\Aut(A_t)|=t!$, so $t\geq r$. The component is a quotient of the Schur double cover of $A_t$.

The representation of $E_1$ pulls back to a nontrivial irreducible representation of this cover of degree $r$. By \cite[Lemma~3.5(1)--(2)]{BNOTV}, this degree is $t-1$ or greater than $2t$. Hence $r=t-1$. The representation of degree $t-1$ is unique and factors through the standard representation of $A_t$ \cite[Lemma~2.5 in the arXiv version]{EJM}. Since $E_1$ acts faithfully, it is isomorphic to $A_{r+1}$ and acts by the standard representation. Conjugation by $\Gamma$ permutes the components, so the sole component $E_1$ is normal in $\Gamma$.
\end{proof}

We now return to arbitrary degree $d\geq3$ and combine the upper bounds with the constructions to prove Theorem~\ref{thm:sharp-intro}.

\begin{proof}[Proof of Theorem~\ref{thm:sharp-intro}]
Equation \eqref{eq:model-lower} and Proposition~\ref{prop:all-degree-upper} give the lower and upper bounds in \textup{(i)}. An indecomposable form in $n\geq3$ variables has no Fermat summands, so $M_{n,d}^{\mathrm{ind}}\leq M_{n,d}$.

To prove \textup{(ii)}, take $n$ sufficiently large. If $d$ is composite, Proposition~\ref{prop:composite-large-orders} gives $M_{n,d}\leq q\beta^n n!$, so \eqref{eq:model-lower} gives equality for both maxima.

Suppose $d$ is prime. Let $G=\Aut(F)$ for a smooth degree-$d$ form $F$ in $n$ variables without Fermat summands. If $G$ is primitive and $|G|\geq dn!$, then $Z(G)=\mu_d$ and $|G/Z(G)|\geq n!$. By Lemma~\ref{lem:primitive-gap}, in suitable coordinates $G$ contains $A_{n+1}$ acting on $V_n$ by its standard representation. Since $d<\binom{n+1}{2}$, Lemma~\ref{lem:alternating-symmetric} gives $S_{n+1}$-invariance of $F$.

If $\gcd(n+1,d-1)=1$, Proposition~\ref{prop:symmetric-existence} gives a smooth $S_{n+1}$-invariant form on $V_n$. By Lemma~\ref{lem:standard-indecomposable} it is indecomposable, and its group contains $\mu_d\times S_{n+1}$. The bound \eqref{eq:prime-upper} gives $M_{n,d}^{\mathrm{ind}}=M_{n,d}=d(n+1)!$.

If $\gcd(n+1,d-1)>1$, the preceding argument and Proposition~\ref{prop:symmetric-existence} give $|\Aut(F)|<dn!$ when $\Aut(F)$ is primitive. Otherwise Proposition~\ref{prop:nonprimitive} gives $|\Aut(F)|\leq dn!$. By \eqref{eq:model-lower}, $M_{n,d}^{\mathrm{ind}}=M_{n,d}=dn!$, since $q=d$ and $\beta=1$.
\end{proof}

\section{Largest orders of automorphism groups}
\label{sec:ordering}

In this section we prove Corollary~\ref{cor:stable-ranking}. We first compare $|\Aut(F)|$ for forms without Fermat summands with $d^{n-\kappa}(n-\kappa)!$ for fixed $\kappa$.

\begin{corollary}
\label{cor:fixed-shift}
Fix $d\geq3$ and an integer $\kappa\geq0$. As $n\to\infty$,
\[
 \sup_F\frac{|\Aut(F)|}{d^{n-\kappa}(n-\kappa)!}
 =O_{d,\kappa}\bigl(n^{\kappa+1}q^{-n}\bigr),
\]
where $F$ runs over smooth degree-$d$ forms in $n$ variables without Fermat summands.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:sharp-intro}\textup{(i)},
\[
 \frac{|\Aut(F)|}{d^{n-\kappa}(n-\kappa)!}
 \leq C_d d^\kappa q^{-n}\frac{(n+1)!}{(n-\kappa)!}
 =O_{d,\kappa}(n^{\kappa+1}q^{-n}).
\]
\end{proof}

With this estimate, we can prove Corollary~\ref{cor:stable-ranking}.

\begin{proof}[Proof of Corollary~\ref{cor:stable-ranking}]
By Corollary~\ref{cor:core}, each $|\Aut(F)|$ has the form $d^{n-r}(n-r)!\,a$ with $0\leq r\leq n$ and $a\in\cO_{r,d}$. Conversely, for each $1\leq r\leq n$ and $a\in\cO_{r,d}$, choose $F_0$ as in the definition of $\cO_{r,d}$ with $|\Aut(F_0)|=a$ and adjoin $n-r$ Fermat summands. The pair $(0,1)$ gives the Fermat form.

Fix $(T,a)$ and write $K=T+1$. Corollary~\ref{cor:fixed-shift} with $\kappa=K$ and the finiteness of each $\cO_{r,d}$ give a constant $B_{d,T}$ such that, for every $r\geq K$ and $b\in\cO_{r,d}$,
\[
 b\leq B_{d,T}d^{r-K}(r-K)!.
\]
For $K\leq r\leq n$ we have $(n-r)!(r-K)!\leq(n-K)!$, so
\[
 \frac{d^{n-r}(n-r)!\,b}{d^{n-T}(n-T)!\,a}\leq\frac{B_{d,T}}{ad(n-T)}.
\]
For all sufficiently large $n$, the bound is less than one for every $T<r\leq n$ and every $b\in\cO_{r,d}$. When $r=T$ and $b<a$, the ratio is $b/a<1$.

Take $n\geq\max_i r_i$ large enough for these comparisons to hold for each of the first $M$ pairs $(T,a)=(r_i,a_i)$. The corresponding orders are strictly decreasing, and each exceeds all orders from later pairs with $r\leq n$.
\end{proof}

\begin{remark}
The Fermat hypersurface and the finite list of exceptions in \cite[Theorem~1.1]{YYZ} and \cite[Theorem~2.3]{EsserLi} give a simple and complete answer to the maximum-order problem. Determining the second largest order for each pair $(n,d)$ would require more calculations and separate arguments for exceptional cases.

The contributor's original question was how the largest few distinct orders compare for fixed $d$ and large $n$. The estimate in Theorem~\ref{thm:uniform-intro} suffices for Corollary~\ref{cor:stable-ranking}. The contributor finds the arithmetic dependence in Theorem~\ref{thm:sharp-intro} more interesting and was pleased to obtain an exact answer for all sufficiently large $n$. The formula depends on whether $d$ is prime and, when it is, on $\gcd(n+1,d-1)$.
\end{remark}

\appendix
\section{Constructions and rigidity}
\label{sec:examples}

In this appendix we give the constructions for the lower bounds and describe the forms with $|\Aut(F)|=M_{n,d}$.

\subsection{Forms with monomial subgroups}

\begin{lemma}
\label{lem:symmetric-power-centre}
Let $d$ be composite and $n\geq3$. If $f$ is a symmetric form of degree $q$ with a mixed monomial and $F=f(x_1^\beta,\ldots,x_n^\beta)$ is smooth, then $F$ is indecomposable.
\end{lemma}

\begin{proof}
Write $H_{ij}=(H_F)_{ij}$ and let $e_i$ be the $i$th coordinate vector. The monomial exponents in $H_{ij}$ are congruent to $-e_i-e_j$ modulo $\beta$. If $i\ne j$, then $H_{ij}\ne0$ by symmetry and the presence of a mixed monomial in $f$. For $A=(a_{ij})\in\cC_F$ and $i\ne j$, comparing the terms of residue $-e_i-e_j$ modulo $\beta$ in $AH_F=H_FA^{\mathsf t}$ and cancelling $H_{ij}$ gives
\[
 A(E_{ij}+E_{ji})=(E_{ij}+E_{ji})A^{\mathsf t},
\]
where $E_{ij}$ is the $(i,j)$ matrix unit. Thus $A$ preserves each coordinate plane $\langle e_i,e_j\rangle$. Since $n\geq3$, their intersections give the coordinate lines, so $A$ is diagonal. The same identity gives $a_{ii}=a_{jj}$. Hence $\cC_F=\C I_n$, and Lemma~\ref{lem:maximal-splitting} gives indecomposability.
\end{proof}

Let $q$ be the smallest prime divisor of $d$ and let $\beta=d/q$. For $r\geq3$, let
\begin{equation}
 \Phi_{r,d}(x_1,\ldots,x_r)
 =\sum_{i=1}^r x_i^d+\left(\sum_{i=1}^r x_i^\beta\right)^q.
 \label{eq:model-family}
\end{equation}

\begin{proposition}
\label{prop:model-family}
For $d\geq3$ and $r\geq3$, the form $\Phi_{r,d}$ is smooth and indecomposable. The group $\Aut(\Phi_{r,d})$ contains a monomial subgroup of order $q\beta^r r!$.
\end{proposition}

\begin{proof}
Write $\Phi=\Phi_{r,d}$ and $S=\sum_i x_i^\beta$. If $\lambda_i^\beta=\omega$ for all $i$, with $\omega\in\mu_q$, then $\diag(\lambda_1,\ldots,\lambda_r)$ preserves $\sum_i x_i^d$ and sends $S$ to $\omega S$, so it preserves $\Phi$. The coordinate permutations normalize this group of $q\beta^r$ diagonal matrices and intersect it trivially. Together they generate a subgroup of $\Aut(\Phi)$ of order $q\beta^r r!$.

The partial derivatives of $\Phi$ are
\[
 \frac{\partial\Phi}{\partial x_i}
 =d x_i^{\beta-1}\bigl((x_i^\beta)^{q-1}+S^{q-1}\bigr).
\]
Suppose $x$ is a nonzero critical point. Then $S\ne0$, since for $S=0$ the derivatives reduce to $d x_i^{d-1}$. Write $z_i=x_i^\beta/S$ for $x_i\ne0$. We have $z_i^{q-1}=-1$ and $\sum_{x_i\ne0}z_i=1$. If $q=2$, each $z_i$ is $-1$, which contradicts $\sum_{x_i\ne0}z_i=1$.

If $q$ is odd, write $m=q-1$ and choose a primitive $2m$-th root $\zeta_{2m}$. With $\zeta_m=\zeta_{2m}^2$, each $z_i$ belongs to $\zeta_{2m}\Q(\zeta_m)$. Their sum is one, so $\zeta_{2m}\in\Q(\zeta_m)$. But $[\Q(\zeta_{2m}):\Q(\zeta_m)]=2$ for even $m$. Thus $\Phi$ is smooth.

If $\beta\geq2$, the form $\sum_i y_i^q+(\sum_i y_i)^q$ has a mixed monomial, so Lemma~\ref{lem:symmetric-power-centre} gives indecomposability.

Suppose $\beta=1$ and let $A=(a_{ij})\in\cC_\Phi$. Write $m=d-2$. The Hessian is $d(d-1)\bigl(\diag(x_i^m)+S^m J\bigr)$, where $J$ is the matrix of ones. Write $b_i=\sum_k a_{ik}$. For $i\ne j$, the $(i,j)$-entry of the centre identity gives
\[
 a_{ij}x_j^m-a_{ji}x_i^m+(b_i-b_j)S^m=0.
\]
For distinct $i,j$, choose $k\notin\{i,j\}$, which is possible since $r\geq3$. The coefficient of $x_k^m$ gives $b_i=b_j$. Comparing the remaining coefficients gives $a_{ij}=a_{ji}=0$. Now $A$ is diagonal, so $b_i=b_j$ gives $a_{ii}=a_{jj}$. Hence $\cC_\Phi=\C I_r$ and $\Phi$ is indecomposable by Lemma~\ref{lem:maximal-splitting}.
\end{proof}

\subsection{Smooth forms on the standard hyperplane}

The coefficient formula below gives the converse in Proposition~\ref{prop:symmetric-existence}.

\begin{proposition}
\label{prop:symmetric-construction}
Let $n\geq2$ and $d\geq2$ with $\gcd(n+1,d-1)=1$. Then $\Theta_{n,d}=\widetilde F|_{V_n}$ is a smooth $S_{n+1}$-invariant form of degree $d$, where
\begin{equation}
 \widetilde F(y_1,\ldots,y_{n+1})
 =[z^d]\prod_{i=1}^{n+1}(1-zy_i)^{(d-1)/(n+1)}.
 \label{eq:coefficient-construction}
\end{equation}
Here $[z^d]$ extracts the coefficient of $z^d$ in the formal expansion at $z=0$.
\end{proposition}

\begin{proof}
Write $N=n+1$ and $m=d-1$. The polynomial $\widetilde F$ in \eqref{eq:coefficient-construction} is symmetric and homogeneous of degree $d$. At $y\in V_n$, write $\prod_{i=1}^N(1-zy_i)^{m/N}=\sum_{j\geq0}c_jz^j$. Differentiate the product with respect to $y_i$ and take the coefficient of $z^{m+1}$ to obtain
\[
 \frac{\partial\widetilde F}{\partial y_i}(y)
 =-\frac mN\sum_{k=0}^m c_{m-k}y_i^k.
\]
At a critical point $y$ of $\widetilde F|_{V_n}$, the partial derivatives of $\widetilde F$ are equal. Let $\lambda$ be the common value of $\sum_{k=0}^m c_{m-k}y_i^k$. Then $A(t)=\sum_{k=0}^m c_{m-k}t^k-\lambda$ is monic of degree $m$ since $c_0=1$, and $A(y_i)=0$ for every $i$.

Let $T(t)=\prod_{i=1}^N(t-y_i)$ and consider the Laurent series
\[
 P(t)=t^m\prod_{i=1}^N(1-y_i/t)^{m/N}
 \in\C((t^{-1})).
\]
By the definitions of $T$ and $P$, we have $P^N=T^m$. The coefficients $c_j$ give $P-A-\lambda\in t^{-1}\C[[t^{-1}]]$. Logarithmic differentiation gives $P'=(m/N)(T'/T)P$.

The poles of $T'/T$ are simple, and $A$ vanishes at each of them, so $(T'/T)A$ is a polynomial. Since $P'-A'=O(t^{-2})$ and $(T'/T)(P-A)=O(t^{-1})$, the polynomial $A'-(m/N)(T'/T)A$ is $O(t^{-1})$ and hence zero.

Hence $(A^N/T^m)'=0$, and $A^N=T^m$ by monicity. Since $\gcd(N,m)=1$, every root multiplicity of $T$ is divisible by $N=\deg T$. Thus all $y_i$ are equal, and $\sum_i y_i=0$ gives $y=0$. This proves that $\Theta_{n,d}$ is smooth.
\end{proof}

\subsection{Decomposable forms}

\begin{proposition}
\label{prop:decomposable-gap}
Fix a prime $d\geq3$. Let $F$ be a smooth degree-$d$ form in $n$ variables without Fermat summands. If $F$ is decomposable, then
\[
 |\Aut(F)|=O_d\bigl((n-1)!\bigr).
\]
In particular, if $n$ is sufficiently large and $|\Aut(F)|=M_{n,d}$, then $F$ is indecomposable.
\end{proposition}

\begin{proof}
Theorem~\ref{thm:sharp-intro}\textup{(i)} gives $|\Aut(F)|\leq A_d(m+1)!$ for smooth degree-$d$ forms in $m\geq3$ variables without Fermat summands. For $m=2$, $|\operatorname{Lin}(X_F)|\leq d!$, so $|\Aut(F)|\leq d\,d!$. Increasing $A_d$ extends the bound to $m=2$.

Write $m_1,\ldots,m_t$ for the dimensions of the $t\geq2$ summands in the maximal additive decomposition of $F$. Each summand is smooth and has no Fermat summands, so $m_i\geq2$. By \eqref{eq:wreath} and \eqref{eq:factorial-packing},
\[
 |\Aut(F)|\leq A_d^t t!\prod_{i=1}^t(m_i+1)!\leq B(A_d)(n-1)!.
\]
By \eqref{eq:model-lower}, $M_{n,d}^{\mathrm{ind}}\geq dn!$. For sufficiently large $n$, the bound for decomposable forms is below $dn!$, so every form with $|\Aut(F)|=M_{n,d}$ is indecomposable.
\end{proof}

\subsection{Forms with maximum group order in composite degree}
\label{sec:extremal-forms}

Under \eqref{eq:standing-sequence}, the right side of \eqref{eq:partition-index-normalized} tends to infinity along any subsequence with $r_j+g_j>1$. Hence
\begin{equation}
 \frac{q^{r_j+g_j}|Q_{1,j}|}{q\ell_j!}\longrightarrow0.
 \label{eq:partition-charge-gap}
\end{equation}

Let $F$ be a smooth degree-$d$ form in $n$ variables without Fermat summands, with $d\geq3$. Suppose a primitive block decomposition of $G=\Aut(F)$ consists of lines and $|G|=q\beta^n n!$. Since $|D|\leq d^n$, we have $[S_n:Q_1]=n!|D|/|G|\leq q^{n-1}$. Along any sequence of such forms with $n\to\infty$, \eqref{eq:standing-sequence} holds. By \eqref{eq:diagonal-sharp} and \eqref{eq:partition-charge},
\[
 q\beta^n n!=|D|\,|Q_1|\leq q^{r+g}\beta^n|Q_1|\leq q\beta^n n!.
\]
By \eqref{eq:partition-charge-gap}, for sufficiently large $n$ we have $r=0$ and $g=1$, so $[n]$ is the only large part. Lemmas~\ref{lem:local-divisor} and~\ref{lem:multi-root} give $|D|\leq d h_{[n]}^{n-1}\leq q\beta^n$. Since $|D|\,|Q_1|=q\beta^n n!$, we obtain
\begin{equation}
 Q_1=S_n,\qquad |D|=q\beta^n,\qquad h_{[n]}=\beta.
 \label{eq:one-dimensional-maximal}
\end{equation}

\begin{theorem}
\label{thm:composite-rigidity}
Fix a composite degree $d$. For all sufficiently large $n$, a smooth degree-$d$ form $F$ in $n$ variables without Fermat summands satisfies $|\Aut(F)|=M_{n,d}$ if and only if in some linear coordinates it is of the form
\[
 F(x_1,\ldots,x_n)=f(x_1^\beta,\ldots,x_n^\beta),
\]
where $f$ is symmetric of degree $q$ and is not proportional to $\sum_i y_i^q$. These forms are all indecomposable.

In these coordinates $\Aut(F)=D_{n,d}\rtimes S_n$, with $S_n$ acting by coordinate permutations and
\[
 D_{n,d}=\{\diag(\lambda_1,\ldots,\lambda_n):
          \lambda_1^\beta=\cdots=\lambda_n^\beta\in\mu_q\}.
\]
Two forms in the stated coordinates are linearly equivalent if and only if their degree-$q$ polynomials $f$ are proportional.
\end{theorem}

\begin{proof}
Suppose $|\Aut(F)|=M_{n,d}=q\beta^n n!$, and write $G=\Aut(F)$. By Proposition~\ref{prop:composite-large-orders}, every primitive block is one-dimensional for sufficiently large $n$. Choose a basis vector on each line. By \eqref{eq:one-dimensional-maximal}, the coordinates of each support vector are congruent modulo $\beta$. Since $n>d$, each vector has a zero coordinate, so $F=f(x_1^\beta,\ldots,x_n^\beta)$ with $\deg f=q$. The group $D_{n,d}$ preserves this form and has order $q\beta^n=|D|$, so $D=D_{n,d}$.

On the monomial group, the homomorphism $\rho\colon\diag(\lambda_i)\sigma\mapsto\diag(\lambda_i^\beta)\sigma$ has kernel $\mu_\beta^n$. The surjective map $y_i=x_i^\beta$ intertwines the action of $G$ on $x$ with that of $\rho(G)$ on $y$. Thus $\rho(G)$ preserves $f$. The projection $\rho(G)\to S_n$ is surjective with kernel $\mu_q$. Since $\beta\geq2$, any coordinate point on $X_F$ would be singular. Thus every pure power $y_i^q$ occurs in $f$. Rescale the $y_i$ so that all coefficients of $y_i^q$ are one. In the resulting coordinates $\rho(G)\subseteq\mu_q^n\rtimes S_n$.

For $n\geq5$, two lifts in $\rho(G)$ of disjoint transpositions preserve a common coordinate line. Their commutator lies in $\mu_q$ and acts trivially on that line, so the lifts commute. A lift of $(i\ j)$ commutes with lifts of all transpositions on $[n]\setminus\{i,j\}$ and hence acts by a common scalar on the other coordinate lines. Divide by this scalar to obtain a lift that fixes those lines pointwise. The square of the lift lies in $\mu_q$ and fixes those lines pointwise, so it is the identity.

Take such a lift $t_i$ for each adjacent transposition, and write $t_i e_i=a_i e_{i+1}$. Then $t_i e_{i+1}=a_i^{-1}e_i$. In the basis $(b_i e_i)$ with $b_1=1$ and $b_{i+1}=a_i b_i$, the $t_i$ are the adjacent coordinate transpositions. Thus $\mu_q\times S_n\leq\rho(G)$. Both groups have order $qn!$, so $\rho(G)=\mu_q\times S_n$ and $f$ is symmetric.

These diagonal changes of coordinates in $y$ lift to diagonal changes in $x$. Since $\mu_\beta^n\subseteq G$, we have $G=\rho^{-1}(\mu_q\times S_n)=D_{n,d}\rtimes S_n$. If $f$ were proportional to $\sum_i y_i^q$, then $F$ would be a Fermat form, contrary to the hypothesis.

Conversely, let $f$ be symmetric of degree $q$ and not proportional to $\sum_i y_i^q$, so $f$ has a mixed monomial. If $F=f(x_1^\beta,\ldots,x_n^\beta)$ is smooth, it is indecomposable by Lemma~\ref{lem:symmetric-power-centre}. The group $D_{n,d}\rtimes S_n$ preserves $F$ and has order $q\beta^n n!$. By Theorem~\ref{thm:sharp-intro}, it equals $\Aut(F)$ for sufficiently large $n$.

Let $G=D_{n,d}\rtimes S_n$ in these coordinates. Every abelian normal subgroup of $G$ has trivial image in $S_n$ for $n\geq5$, so $D_{n,d}$ is characteristic in $G$. The common eigenspaces of $D_{n,d}$ are the coordinate lines because $\mu_\beta^n\subseteq D_{n,d}$. A normalizing matrix is therefore monomial. After multiplying by a permutation, write it as $\Lambda=\diag(\lambda_i)$. The product $\Lambda(i\ j)\Lambda^{-1}(i\ j)$ lies in $D_{n,d}$ and fixes every other coordinate line pointwise. This gives $\lambda_i^\beta=\lambda_j^\beta$ for all $i,j$. Thus $\Lambda\in\C^\times\mu_\beta^n$ and $N_{\GL(n,\C)}(G)=\C^\times G$.

A linear equivalence between two such forms normalizes $G$ and hence belongs to $\C^\times G$, so the forms are proportional. The map $x\mapsto(x_1^\beta,\ldots,x_n^\beta)$ is surjective, so the polynomials $f$ are proportional as well. Conversely, rescaling $x$ by a $d$th root of a proportionality factor gives a linear equivalence.
\end{proof}

For sufficiently large $n$, consider the open subset of $\Pp\bigl((\Sym^q(\C^n)^\vee)^{S_n}\bigr)$ where $f(x_1^\beta,\ldots,x_n^\beta)$ is smooth, with the point $[\sum_i y_i^q]$ removed. By Theorem~\ref{thm:composite-rigidity}, this subset parametrizes the linear equivalence classes. It is nonempty by Proposition~\ref{prop:model-family}.

\subsection{Forms with maximum group order in prime degree}

Fix a prime $d\geq3$ in this subsection. For primitive groups we use the standard representation from the proof of Theorem~\ref{thm:sharp-intro}. If $\Aut(F)$ is nonprimitive and has order $dn!$, Proposition~\ref{prop:nonprimitive} gives two possibilities for the block dimensions.

\begin{corollary}
\label{cor:primitive-stabilizer}
Fix a prime $d\geq3$. For all sufficiently large $n$, let $F$ be a smooth degree-$d$ form in $n$ variables without Fermat summands. If $\Aut(F)$ is primitive and $|\Aut(F)|\geq dn!$, then $F$ is linearly equivalent to an $S_{n+1}$-invariant form on $V_n$, with $\Aut(F)=\mu_d\times S_{n+1}$ in these coordinates.
\end{corollary}

\begin{proof}
The proof of Theorem~\ref{thm:sharp-intro} shows that $F$ is $S_{n+1}$-invariant in suitable coordinates on $V_n$. Thus $\mu_d\times S_{n+1}\leq\Aut(F)$, and equality follows from \eqref{eq:prime-upper}.
\end{proof}

\begin{proposition}
\label{prop:nonprimitive-equality}
Fix a prime $d\geq3$. For all sufficiently large $n$, let $F$ be a smooth degree-$d$ form in $n$ variables without Fermat summands. If $G=\Aut(F)$ is nonprimitive and $|G|=dn!$, then in suitable linear coordinates $G=\mu_d\times S_n$, where $S_n$ acts by coordinate permutations.
\end{proposition}

\begin{proof}
Use the two possibilities for the block dimensions in Proposition~\ref{prop:nonprimitive}. Suppose first that all blocks are one-dimensional. By \eqref{eq:one-dimensional-maximal} with $q=d$ and $\beta=1$, we have $Q_1=S_n$ and $|D|=d$. Thus $D=\mu_d$.

Each adjacent transposition has a unique involutory lift $t_i$ because the central kernel $\mu_d$ has odd order. For $i\ne k$, let $m$ be the order of $(i\ i+1)(k\ k+1)$. Conjugation by $t_i$ inverts the central element $(t_it_k)^m\in\mu_d$. Since $\mu_d$ has odd order, $(t_it_k)^m=1$. The Coxeter presentation gives a complement $S_n$ in $G$.

Let $S_{n-1}$ be the subgroup of the complement preserving a chosen coordinate line. The representation of the complement on $\C^n$ is induced from the character of $S_{n-1}$ on that line. The sign character would give the sign twist of the permutation representation. Since $d$ is odd, $F$ would be alternating and divisible by the Vandermonde product of degree $\binom n2>d$. Hence the character is trivial and the complement acts by coordinate permutations.

Now suppose the blocks have dimensions $1$ and $n-1$, and write $W$ for the active block. Their dimensions differ, so $G$ preserves both. By Lemma~\ref{lem:one-linear-block}, $D=\mu_d$. The restriction $G\to\GL(W)$ is faithful because its kernel consists of elements of $D$ acting trivially on $W$. Its image $\Gamma$ is primitive, so by Schur's lemma its centre consists of the scalar matrices in $\Gamma$. These are exactly the images of elements of $D$, so $|\Gamma/Z(\Gamma)|=n!$, and Lemma~\ref{lem:primitive-gap} gives a subgroup $A_n$ acting on $W$ by its standard representation. The inverse image of $A_n$ in $G$ fixes the one-dimensional block pointwise because $A_n$ has no nontrivial one-dimensional character for $n\geq5$.

Expand $F$ in the coordinate on the one-dimensional block. Each coefficient is an $A_n$-invariant form on $W$ of degree at most $d$. The argument of Lemma~\ref{lem:alternating-symmetric} gives $S_n$-invariance of these coefficients when $d<n(n-1)/2$. In the permutation representation of $S_n$, the trivial and standard summands give $\C^n=\C(1,\ldots,1)\oplus V_{n-1}$. Thus $\mu_d\times S_n\leq G$ in these coordinates, and both groups have order $dn!$.
\end{proof}

\begin{theorem}
\label{thm:prime-rigidity}
Fix a prime $d\geq3$. For all sufficiently large $n$, the smooth degree-$d$ forms $F$ in $n$ variables without Fermat summands for which $|\Aut(F)|=M_{n,d}$ are, up to linear equivalence, as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $\gcd(n+1,d-1)=1$, they are the smooth $S_{n+1}$-invariant forms on $V_n$, with $\Aut(F)=\mu_d\times S_{n+1}$.
\item If $\gcd(n+1,d-1)>1$, they are the smooth symmetric forms on $\C^n$ without Fermat summands, with $\Aut(F)=\mu_d\times S_n$.
\end{enumerate}
These forms are all indecomposable.
\end{theorem}

\begin{proof}
Suppose $|\Aut(F)|=M_{n,d}$. In \textup{(i)}, $M_{n,d}=d(n+1)!$, so $\Aut(F)$ is primitive by Proposition~\ref{prop:nonprimitive} and Corollary~\ref{cor:primitive-stabilizer} applies. In \textup{(ii)}, $M_{n,d}=dn!$, and Corollary~\ref{cor:primitive-stabilizer} and Proposition~\ref{prop:symmetric-existence} imply that $\Aut(F)$ is nonprimitive. Proposition~\ref{prop:nonprimitive-equality} gives the stated group.

Conversely, Lemma~\ref{lem:standard-indecomposable} gives indecomposability in \textup{(i)}. The indicated groups preserve the forms and have order $M_{n,d}$. In \textup{(ii)}, indecomposability then follows from Proposition~\ref{prop:decomposable-gap}.
\end{proof}

\subsection{Linear equivalence in prime degree}

\begin{proposition}
\label{prop:extremal-equivalence}
Fix a prime $d\geq3$ and take $n$ sufficiently large. If $\gcd(n+1,d-1)=1$, the smooth locus of $\Pp\bigl((\Sym^d V_n^\vee)^{S_{n+1}}\bigr)$ parametrizes the linear equivalence classes in Theorem~\ref{thm:prime-rigidity}\textup{(i)}.

If $\gcd(n+1,d-1)>1$, the classes are the orbits of
\[
 \{uI_n+vJ_n:u(u+nv)\neq0\}/\C^\times
\]
on the projective classes of smooth indecomposable forms in $(\Sym^d(\C^n)^\vee)^{S_n}$. Here $J_n$ is the $n\times n$ matrix all of whose entries are one, and $S_n$ acts by coordinate permutations.
\end{proposition}

\begin{proof}
By Theorem~\ref{thm:prime-rigidity}, $\Aut(F)=\mu_d\times S_N$, with $N=n+1$ in the first case and $N=n$ in the second. A linear equivalence therefore normalizes the derived group $A_N$.

Every automorphism of $A_N$ for $N\geq7$ is induced by conjugation by a permutation \cite[Theorem~2.3]{Wilson}. The centralizer of $A_N$ on $V_{N-1}$ consists of scalars by Schur's lemma. On $\C^N$, the centralizer consists of invertible matrices with constant diagonal entries and constant off-diagonal entries by double transitivity. Thus
\[
 \begin{gathered}
 N_{\GL(V_{N-1})}(A_N)=\C^\times S_N,\\
 N_{\GL(N,\C)}(A_N)=\{uI_N+vJ_N:u(u+Nv)\neq0\}\,S_N.
 \end{gathered}
\]
The $S_N$ factors fix the forms, and scalar matrices give all nonzero rescalings.
\end{proof}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}